\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={A Direct Lyapunov Certificate for Nonradial Stability of Three-Dimensional Cubic NLS Collapse},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\Lip}{Lip}

\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\dist}{dist}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}

\begin{document}

\title{A Direct Lyapunov Certificate for Nonradial Stability of\texorpdfstring{\\}{ }Three-Dimensional Cubic NLS Collapse}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 2 January 2027}

\begin{abstract}
We give a direct Lyapunov proof of nonradial stability for the first Case~II self-similar profile $(b,Q)$ of Dahne and Figueras for the three-dimensional focusing cubic nonlinear Schr\"odinger equation. An earlier proof of this open-basin result (Zenodo 25729638, Note~2) uses a spectral count. Here a radial rank-one feedback moves the phase eigenvalue from zero to within $5\times10^{-7}$ of $-1/2$. By interval arithmetic we certify a bounded symmetric form on global $\dot H^1(\mathbb R^3)$ with strict dissipation in every angular sector and exactly four negative directions, matching the remaining growing symmetries. The form gives exponential decay modulo all five symmetries without a spectral search. Although $Q$ has infinite mass, every $u_0\in H^1(\mathbb R^3)$ with $\|\nabla(u_0-Q)\|_2$ sufficiently small blows up at a finite time $T=a^2/(2b)$. With a fixed center, scale $\lambda(t)=\sqrt{2b(T-t)}$ and phase $\theta_0+b^{-1}\log(a/\lambda(t))$, the rescaled solution converges to $Q$ in global $\dot H^1$ at rate $O((\lambda(t)/a)^\nu)$ for some $\nu>0$.
\end{abstract}

\maketitle

\section{Introduction}

Wave collapse in the three-dimensional focusing cubic nonlinear Schr\"odinger equation (NLS),
\begin{equation}
i u_t + \Delta u + |u|^2 u = 0, \qquad (t,x)\in [0,T)\times\mathbb{R}^3,
\label{eq:nls}
\end{equation}
is a canonical model of self-focusing in nonlinear optics, Bose--Einstein condensates, and Langmuir turbulence. In the mass-supercritical case here ($s_c=1/2$), a self-similar core shrinks at scale $\lambda(t)=\sqrt{2b(T-t)}$. Its profile $Q$ has a slowly decaying oscillatory tail, $|Q(r)|\sim c/r$. Thus $Q$ has finite gradient norm but infinite mass. How can one certify that nonspherical perturbations decay in the rescaled gradient norm over all of space?

Numerical evidence includes nonradial simulations~\cite{Landman1991} (see also Ref.~\cite{DS}, Sec.~1.1) and radial computations with relative rate errors of order $10^{-5}$ at focusing scales $\sim 10^{-6}$~\cite[Sec.~4, Fig.~12]{YRZ}. Rigorous constructions of cubic profiles were given by Donninger and Sch\"orkhuber~\cite[Theorems~1.1 and 1.4]{DS} and Dahne and Figueras~\cite{DF}. For slightly mass-supercritical powers in dimensions $1$ through $5$, Merle, Rapha\"el, and Szeftel proved stability of a self-similar blowup regime~\cite[Theorem~1.2]{MRS}. For nonvanishing profiles with self-similar decay and $0<s_c<1$, Li~\cite[Eqs.~(1.5)--(1.8), Theorems~1.1, 1.4, and 1.5]{Li} established finite-codimension stability and, under mode stability (Assumption~1.2), stability for all small perturbations in $\dot H^\sigma$ with $0<\sigma-s_c\ll1$ and for an open set in $H^1$. Li's low- and high-energy analyses (Ref.~\cite{Low}, Theorem~1.1; Ref.~\cite{High}, Theorems~1.2 and 1.3) together verify mode stability for the Bahri--Martel--Rapha\"el profiles~\cite[Theorem~1]{BMR} when $0<s_c\ll1$ and $1\le d\le10$.

At the cubic exponent, an anonymous preprint~\cite[Theorem~1.1 and Corollary~1.2]{Anon} verifies Li's mode condition for the Donninger--Sch\"orkhuber enclosure. For the first Dahne--Figueras profile, Note~2 of Ref.~\cite{Notes} already gives nonradial stability in global $\dot H^1$ and an open set of finite-mass $H^1$ data (Theorems~A and B, Corollary~1.1, and Proposition~9.1). Its proof combines high-angular energy estimates with low-sector spectral counts. Note~6 of Ref.~\cite[Theorem~A of Note~6]{Next} treats $1/2<\sigma\le1$ and regular backgrounds; Note~7 (Theorems~A and B) gives a direct quadratic estimate for radial data in $\dot H^1\cap\dot H^2$.

Here we give a different proof of the nonradial open-basin result. A single dissipation and index certificate in $\dot H^1$ covers all angular momenta, including the symmetry sectors. We use the first Case~II pair $(b,Q)$ of Dahne and Figueras~\cite[Theorems~3.1, 3.3, and 3.4, Table~2, row~1]{DF}, with
\begin{equation}
\begin{aligned}
b&\in[0.917356105,0.917356181],\\
Q(0)&\in[1.8856569,1.8856571].
\end{aligned}
\label{eq:df-box}
\end{equation}

\begin{theorem}[Nonradial open-basin stability]
\label{thm:main}
Let $(b,Q)$ be the first Case~II three-dimensional cubic self-similar profile of Dahne and Figueras~\cite[Theorems~3.1 and~3.3, Table~2, row~1]{DF}, satisfying Eq.~\eqref{eq:df-box} and $Q\in\dot{H}^1(\mathbb{R}^3;\mathbb{C})$. There exist constants $\varepsilon,\nu>0$ such that the nonempty, $H^1$-open set of finite-mass initial data
\begin{equation}
\mathcal{O}=\{u_0\in H^1(\mathbb{R}^3;\mathbb C): \|\nabla(u_0-Q)\|_2<\varepsilon\}
\label{eq:open-set}
\end{equation}
has the following property. For every $u_0\in\mathcal{O}$, there exist $a>0$, $x_*\in\mathbb{R}^3$, and $\theta_0\in\mathbb{R}$ such that the maximal forward existence time of the $H^1$ solution $u$ to Eq.~\eqref{eq:nls} is $T=a^2/(2b)$, and with $\lambda(t)=\sqrt{2b(T-t)}$ and $\theta(t)=\theta_0+b^{-1}\log(a/\lambda(t))$,
\begin{equation}
\|\lambda e^{-i\theta}u(t,x_*+\lambda\,\cdot)-Q\|_{\dot H^1(\mathbb R^3)}=O((\lambda/a)^\nu)
\label{eq:main-rate}
\end{equation}
as $t\uparrow T$.
\end{theorem}

The basin is the intersection of $H^1$ with a ball centered at $Q$ in $X=\dot H^1(\mathbb R^3;\mathbb C)$, identified with its $L^6$ representative. Figure~\ref{fig:overview} relates the physical scale to the angular estimates behind the theorem.

\begin{figure*}[t]
\centering
\includegraphics[width=\linewidth]{Overview.pdf}
\caption{(a)~The curves mark one similarity length on either side of the fixed center $x_*$ along a spatial axis. The rescaled field $W$ converges in global $\dot H^1$. (b)~Negative-index upper bounds per real harmonic for the shifted energy $P-\eta K$ (circles) and dissipation $D-\eta K$ (squares). Multiplicity gives $1+3=4$ energy directions. Filled and open markers show row-sum bounds from two integer congruences against the dashed threshold $1$. For $\ell\ge3$ the numbers below the plot bound the interior potential eigenvalues from below at $\ell=3$; the centrifugal term increases thereafter.}
\label{fig:overview}
\end{figure*}

The decisive step is a computer-assisted Lyapunov inequality directly on $X$ that avoids a spectral search and a spectral-mapping theorem. After adding a radial rank-one phase feedback that moves the zero phase eigenvalue to within $5\times10^{-7}$ of $-1/2$, we construct a bounded symmetric quadratic form $P$ whose dissipation $-2P(f,Bf)$ is strictly coercive in $\dot{H}^1$ and whose negative index (with margin $\eta=10^{-3}$) is at most $4$---matching the four remaining unstable symmetry directions (three translations and one scale--phase mode). Backward integration along the four-dimensional unstable subspace $U$ forces $P|_U<0$; the index bound then implies coercivity of $P$ on the $P$-orthogonal complement $U^{\perp_P}$, immediately yielding exponential decay of the original linearized semigroup on the quotient $X/E$ by all five symmetry modes. From this quotient decay, endpoint Strichartz estimates~\cite{KT} produce a smooth time-one map and a continuous stable graph of codimension five in $X$, whose five symmetry parameters are filled for rough $H^1$ data by Brouwer degree (cf.~\cite{KS}).

Sections~\ref{sec:linear} and~\ref{sec:certificate} derive the tail obstruction and pass from the form certificate to quotient decay. Section~\ref{sec:nonlinear} returns to physical time. The Supplement gives the continuum estimates and the interval and integer calculations.

\section{Linearized Dynamics and Tail Obstruction}
\label{sec:linear}

Introduce the renormalized variables
\begin{equation}
\begin{gathered}
s=\log(a/\lambda),\quad t=a^2(1-e^{-2s})/(2b),\\
W(s,y)=\lambda e^{-i(\theta_0+s/b)}u(t,x_*+\lambda y).
\end{gathered}
\label{eq:renorm}
\end{equation}
With the scaling generator $\Lambda=1+y\cdot\nabla$, Eq.~\eqref{eq:nls} becomes the autonomous evolution
\begin{equation}
W_s = \frac{i}{b}\bigl(\Delta W - W + |W|^2 W\bigr) - \Lambda W,
\label{eq:W-eq}
\end{equation}
for which $W=Q$ is a stationary solution. In radial coordinates, $p(r)=rQ(r)$ satisfies the ordinary differential equation
\begin{equation}
p'' + ibr p' + \bigl(|p|^2/r^2 - 1\bigr)p = 0.
\label{eq:p-ode}
\end{equation}

Let $A$ be the real linearization of Eq.~\eqref{eq:W-eq} at $Q$ on $X=\dot{H}^1(\mathbb{R}^3;\mathbb{C})$. Decomposing perturbations into real spherical harmonics normalized with respect to probability measure on $\mathbb{S}^2$ (so the constant harmonic is $1$), multiplying each harmonic component by $r$ to form $f(r)=r\,\delta Q_{\ell,m}(r)$, and identifying $\mathbb{C}\simeq\mathbb{R}^2$ via $z\leftrightarrow(\RePart z,\ImPart z)$ with $Jz=-iz$, i.e., $J(x,y)=(y,-x)$, the linearized operator decouples in angular momentum $\ell\ge 0$ as
\begin{equation}
A = \frac{1}{b}J(K_\ell + 1 - V) - r\partial_r, \qquad K_\ell = -\partial_r^2 + \frac{\ell(\ell+1)}{r^2},
\label{eq:A-def}
\end{equation}
where $Vz=2|Q|^2z+Q^2\bar{z}$, or in real matrix notation $V=V(Q,Q)$ with $V(q,d)=(q\cdot d)I+qd^t+dq^t$. The squared homogeneous gradient norm on each real harmonic is $K_\ell[f]=\int_0^\infty (|f'|^2+\ell(\ell+1)|f/r|^2)\,dr$, which equals the full-space $\dot{H}^1$ norm squared of that component divided by $4\pi$. We multiply the sum of sector forms by $4\pi$ when using the full-space norm.

Setting $V=0$ in Eq.~\eqref{eq:A-def} gives the free dilation--Schr\"odinger generator, which generates a strongly continuous group on $X$ (obtained by applying Eq.~\eqref{eq:renorm} with $a=1,x_*=0,\theta_0=0$ to the free Schr\"odinger group) with Schwartz functions as a core. By smoothness of $Q$ and the tail bounds $Q=O(r^{-1})$, $Q'=O(r^{-2})$, $Q''=O(r^{-3})$ proved in the supplement, we have $V\in L^\infty$ and $\nabla V\in L^3$, so $V$ is a bounded operator on $X$. Consequently, $A$ and any bounded finite-rank perturbation of $A$ share the same domain $D(A)$ and Schwartz core.

In full-space notation, the symmetries of Eq.~\eqref{eq:nls} generate a five-dimensional $A$-invariant subspace $E\subset D(A)$ spanned by
\begin{equation}
\begin{gathered}
g=iQ\ (0),\quad e_j=\partial_j Q\ (1)\quad(1\le j\le3),\\
e_T=\Lambda Q+iQ/b\ (2),
\end{gathered}
\label{eq:E-modes}
\end{equation}
with the indicated eigenvalues. Domain membership follows directly from differentiating the exact phase, translation, and dilation orbits of $Q$ in $X$ (see Supplement, Sec.~S1), and the five vectors are linearly independent because $Q(0)>0$ and $Q$ is nonconstant.

A naive energy approach using the unmodified Hessian $K_\ell - V$ fails qualitatively in the radial sector ($\ell=0$) because of the infinite-mass tail of $Q$. From the validated interior orbit enclosure at $R=24$ (Supplement, Sec.~S2), a single Cartesian component already yields $|p(24)|>1.40577$, and the analytic exterior bound $|(r^{i/b}p)'|\le 6/r^3$ for $r\ge 24$ (Sec.~S3) implies
\begin{equation}
\liminf_{r\to\infty} |p(r)| > 1.4005.
\label{eq:tail-lower}
\end{equation}
Hence both eigenvalues of $r^2 V(Q,Q)$---namely $|p|^2$ and $3|p|^2$---asymptotically exceed $1.4005^2 > 1.96$, which lies strictly above the logarithmic Hardy kinetic threshold $1/4$. Testing $K_0-V$ on radial functions $f(r)=r^{1/2}h(\log r)$ supported on arbitrarily remote logarithmically long annuli turns the kinetic energy into $\int(|h'|^2+\tfrac{1}{4}|h|^2)$, producing infinitely many negative directions. No finite number of orthogonality conditions can render $K_0-V$ coercive.

\section{Certified Lyapunov Form and Quotient Decay}
\label{sec:certificate}

To overcome the tail obstruction simultaneously in energy and dissipation, we add the inverse-square weight $w(r)=10/(10+r^2)$ and finite-rank corrections on the lowest three angular sectors $\ell=0,1,2$:
\begin{equation}
\begin{gathered}
P[f] = \langle f,(K_\ell+w-V)f\rangle+x^t M_\ell x,\\
x=\int_0^{24} H_\ell^t f\,dr,
\end{gathered}
\label{eq:P-def}
\end{equation}
with $M_\ell=M_\ell^t$ and $M_\ell=0$ for $\ell\ge 3$. The scalar $w$ contributes a positive inverse-square term to both $P$ and its dilation--Schr\"odinger dissipation at infinity. For $\ell=0,1,2$, the columns of $H_\ell$ are compactly supported open cubic B-splines on $[0,24]$ multiplied by the quadratic chirp $\exp(J b_c r^2/2)$ (with $b_c$ the machine value of $0.91735615$), which absorbs the leading adjoint oscillation and yields $m=96,62,44$ real moments per harmonic, respectively.

To make the dissipation strictly positive even along the zero-eigenvalue phase line $\mathbb{R}g$, we introduce the radial rank-one feedback
\begin{equation}
B = A + g\,\ell_0, \qquad \ell_0(f) = v^t x\ \ (\ell=0),
\label{eq:B-def}
\end{equation}
acting only in the $\ell=0$ sector (where $g$ is represented by $ip$) and with $B=A$ for $\ell\ge 1$. Write $D[f]=-2P(f,Bf)$. On $E$, $B$ is triangular with eigenvalues $\ell_0(g), 1, 1, 1, 2$.

\begin{theorem}[Computer-assisted form certificate]
\label{thm:cert}
For the profile $(b,Q)$ in Eq.~\eqref{eq:df-box}, there exist explicit symmetric matrices $M_0,M_1,M_2$ and a radial vector $v$ such that the real bounded symmetric form $P$ obtained as $4\pi$ times the sum of Eq.~\eqref{eq:P-def} over all real spherical harmonics satisfies, with $\eta=10^{-3}$,
\begin{align}
|\ell_0(g)+1/2| &< 5\times 10^{-7}, \label{eq:cert-phase}\\
-2P(f,Bf) &\ge \eta\|f\|_X^2 \qquad \text{for all } f\in D(B), \label{eq:cert-diss}\\
\ind_-(P - \eta\|\cdot\|_X^2) &\le 4. \label{eq:cert-ind}
\end{align}
\end{theorem}

\begin{table*}[t]
\caption{Certified negative-index upper bounds per real spherical harmonic for $P-\eta K_\ell$ (energy) and $D-\eta K_\ell$ (dissipation) with $\eta=10^{-3}$, from the interval transfer-matrix sweeps, exact dyadic-integer congruences ($S=2^{144}$ for Eig., $2^{160}$ for $LDL^t$), and independent verification. For $\ell=0,1,2$, the excess is $(\text{local negatives})+(\text{reduced negatives})-m$. All row-sum error bounds lie strictly below the invertibility threshold $1$, and the radial phase feedback satisfies $\ell_0(g)\in[-0.500000287,-0.499999713]$.}
\label{tab:inertia}
\begin{ruledtabular}
\begin{tabular}{cccccccrr}
$\ell$ & Form & $m$ & Local neg. & Reduced neg. & Excess & Mult. & Eig.\ row bound & $LDL^t$ row bound \\
\hline
0 & Energy ($P$) & 96 & 2 & 95 & 1 & 1 & $2.731\times 10^{-7}$ & $4.611\times 10^{-7}$ \\
0 & Dissip.\ ($D$) & 96 & 2 & 94 & 0 & 1 & $1.421\times 10^{-2}$ & $1.012\times 10^{-2}$ \\
1 & Energy ($P$) & 62 & 1 & 62 & 1 & 3 & $1.220\times 10^{-7}$ & $8.855\times 10^{-8}$ \\
1 & Dissip.\ ($D$) & 62 & 1 & 61 & 0 & 3 & $1.677\times 10^{-4}$ & $9.022\times 10^{-5}$ \\
2 & Energy ($P$) & 44 & 0 & 44 & 0 & 5 & $5.513\times 10^{-8}$ & $2.692\times 10^{-8}$ \\
2 & Dissip.\ ($D$) & 44 & 0 & 44 & 0 & 5 & $8.348\times 10^{-4}$ & $5.331\times 10^{-4}$ \\
$\ge 3$ & Energy ($P$) & 0 & 0 & --- & 0 & $2\ell+1$ & \multicolumn{2}{c}{Interior potential min.\ eig.\ $>0.02727$ ($\ell=3$)} \\
$\ge 3$ & Dissip.\ ($D$) & 0 & 0 & --- & 0 & $2\ell+1$ & \multicolumn{2}{c}{Interior potential min.\ eig.\ $>0.02655$ ($\ell=3$)} \\
\end{tabular}
\end{ruledtabular}
\end{table*}

The proof of Theorem~\ref{thm:cert} (Supplement, Secs.~S1--S6) combines five steps:
(i)~\emph{Interior orbit enclosure.} Starting from Eq.~\eqref{eq:df-box}, a series through degree 20 in $r^2$ encloses $p$ on $[0,1/4]$, and degree-9 shadow-arc polynomials on the remaining $24{,}320$ cells of width $h=1/1024$ enclose $p$ on $[1/4,24]$ via an oscillator energy $E^2=|e'|^2+\omega^2|e|^2$ for the gauged error $e=e^{ibr^2/4}(p-p_c)$, yielding $\max E < 6.360\times 10^{-5}$, $|p(24)|< 1.426528 < 1.43$, and $|p'(24)|< 0.064847 < 0.067$.

(ii)~\emph{Analytic exterior closure.} On $[24,\infty)$, a monotone flux identity for $a^2-|p'|^2-a^4/(2r^2)$ closes $a=|p|\le 1.45$; monotonicity of $|Q|$ excludes the fast branch (equivalently use Hardy and finite gradient energy); and two integrations by parts establish $|(r^{i/b}p)'|\le 6/r^3$, $|(r^{i/b}p)'-kF/i|\le 30/r^5$, and $r^2|P_0g|\le 13.5$. On the continuum exterior integral (with no artificial boundary condition at $r=24$), the remaining dissipation potential exceeds $2.9/r^2$, bounding the entire exterior feedback cost by $13.5^2 u^2/(2.9\cdot 24)\le 3u^2$.

(iii)~\emph{Finite-element lower bound and transfer elimination.} On each interior cell, splitting $f$ into its linear interpolant and a zero-endpoint remainder and applying the antiperiodic and Dirichlet Poincar\'e inequalities ($\|f-v_0\|_{\mathrm{rms}}\le hG/3$, $\|e_0\|_{\mathrm{rms}}\le hE_0/3$) bounds the continuum form below by a nodal quadratic form coupled to the moment multipliers $\zeta$ and auxiliary variables $(y,u)$, rigorously controlling unresolved sub-grid oscillations. Two-component transfer matrices eliminate the $24{,}576$ free nodal pairs without forming a dense matrix, certifying outward-endpoint determinant margins $>0.011$ across all eight sweeps and reducing each corrected sector to a small $(2m)\times(2m)$ interval saddle matrix.

(iv)~\emph{Exact integer congruence.} At the true nodes and moments the continuum form bounds the supremum over $\zeta$. Eliminating this negative block first subtracts exactly $m$ negative directions. For each reduced interval matrix $A_*$, exact dyadic arithmetic certifies that the row-sum error of a congruence relative to a sign diagonal is less than one (Supplement, Eq.~(S30)). Table~\ref{tab:inertia} reports the certified counts both from the eigendecomposition congruence (row bound at most $0.01421$) and from an independent pivoted-$LDL^t$ congruence (row bound at most $0.01012$).

(v)~\emph{Uniformity for $\ell\ge 3$.} Independently of the transfer sweep, completing the square against the cross term $2Uf^t J f'$ at $\ell=3$ using the remaining $0.999|f'|^2$ bounds the smallest pointwise eigenvalue of the resulting $2\times 2$ forms below by $0.02727$ (energy) and $0.02655$ (dissipation) across all $24{,}576$ cells (consistent with the uncorrected $\ell=3$ sweep, which has zero local negatives and determinant margins $>0.037$). For $\ell>3$, both forms increase by the nonnegative multiplier $0.999(\ell(\ell+1)-12)/r^2$. Orthogonal summation over real spherical harmonics of multiplicity $2\ell+1$ gives $\ind_-(P-\eta\|\cdot\|_X^2)\le 1\cdot 1 + 1\cdot 3 = 4$ and Eq.~\eqref{eq:cert-diss} on the Schwartz core, hence on $D(B)$ by density.

\emph{Reproducibility assumptions.}---The computer-assisted bounds rely on center--radius interval arithmetic in binary extended-precision \texttt{long double} ($\ge 64$-bit significand, round-to-nearest, no floating-point reassociation or contraction, e.g., x86-64 GNU/Linux with \texttt{-fno-fast-math -ffp-contract=off}), conservative binary64 export with 17 significant digits, and exact arbitrary-precision integer arithmetic for the final congruences and phase-feedback enclosure. The verification scripts, correction matrices, and exported interval tables are retained in the public package. 

We now prove the decisive dynamical step: passing from the finite negative index of $P$ to exponential decay of the original linearized group $e^{sA}$ on the quotient $X/E$.

\begin{proposition}[Feedback-to-quotient decay]
\label{prop:quotient}
Under Theorem~\ref{thm:cert}, there exist constants $C,\delta>0$ such that for all $f\in X$ and $s\ge 0$,
\begin{equation}
\dist_X\bigl(e^{sA}f, E\bigr) \le C e^{-\delta s}\,\dist_X(f,E).
\label{eq:quotient-decay}
\end{equation}
\end{proposition}

\begin{proof}
Because $|\ell_0(g)+1/2|<5\times 10^{-7}$, the restriction of $B=A+g\ell_0$ to $E$ is triangular with eigenvalues $\ell_0(g)<0$ and $1,1,1,2>0$. Let $U\subset E$ be the four-dimensional sum of positive eigenspaces of $B|_E$, spanned explicitly by $e_1,e_2,e_3$ and $e_T + g\,\ell_0(e_T)/(2-\ell_0(g))$. For any nonzero $u\in U$, the trajectory $e^{sB}u$ decays exponentially as $s\to -\infty$ and lies in $D(B)$. Integrating Eq.~\eqref{eq:cert-diss} along $e^{sB}u$ from $-\infty$ to $0$ yields
\begin{equation}
\begin{aligned}
P[u]&=\int_{-\infty}^0 2P(e^{sB}u,B e^{sB}u)\,ds\\
&\le -\eta\int_{-\infty}^0 \|e^{sB}u\|_X^2\,ds <0.
\end{aligned}
\label{eq:P-neg-U}
\end{equation}
Thus $P|_U$ is strictly negative definite. In particular both $P$ and its shift in Eq.~\eqref{eq:cert-ind} have negative index exactly four. Hence the $P$-orthogonal complement $Y=U^{\perp_P}=\{y\in X : P(y,u)=0\ \forall u\in U\}$ is a closed complement to $U$ in $X$ with a bounded projection $\Pi:X\to Y$ along $U$.

We claim that for every $y\in Y$,
\begin{equation}
P[y] \ge \eta\,\dist_X(y,U)^2 \ge \eta\|\Pi\|^{-2}\|y\|_X^2.
\label{eq:Y-coercive}
\end{equation}
Indeed, if $P[y]<\eta\,\dist_X(y,U)^2$ for some $y\in Y\setminus\{0\}$, then for every $u\in U$ we would have, by $P$-orthogonality and Eq.~\eqref{eq:P-neg-U},
\[
P[y+u] < \eta\,\dist_X(y,U)^2 \le \eta\|y+u\|_X^2.
\]
Hence $P-\eta\|\cdot\|_X^2$ would be strictly negative definite on the five-dimensional subspace $\mathbb{R}y\oplus U$, contradicting Eq.~\eqref{eq:cert-ind}. The second inequality in Eq.~\eqref{eq:Y-coercive} follows from $\|y\|_X=\|\Pi(y+u)\|_X\le \|\Pi\|\,\|y+u\|_X$ for all $u\in U$.

Now let $f\in D(B)$ and set $y(s)=\Pi e^{sB}f$. Since $U$ is $B$-invariant, we have $(I-\Pi)e^{sB}f\in U$ and $B(I-\Pi)e^{sB}f\in U$. Using $P$-orthogonality of $y(s)\in Y$ to $U$, we compute
\begin{align}
\frac{d}{ds}P[y(s)] &= 2P\bigl(y(s),\Pi B e^{sB}f\bigr) \nonumber\\
&= 2P\bigl(y(s), B y(s)\bigr) \nonumber\\
&\le -\eta\|y(s)\|_X^2 \le -\frac{\eta}{\|P\|}P[y(s)].
\end{align}
Integrating in $s\ge 0$ and applying Eq.~\eqref{eq:Y-coercive} gives exponential decay of $\|y(s)\|_X$, which extends from $D(B)$ to all $f\in X$ by density:
\[
\dist_X(e^{sB}f, U) \le C e^{-\delta s}\,\dist_X(f,U), \quad s\ge 0,
\]
with $\delta = \eta/(2\|P\|)$. Passing to the further quotient by $E/U$ preserves this decay bound with $U$ replaced by $E$. Finally, since $E$ is invariant under both $e^{sA}$ and $e^{sB}$ and $(B-A)X\subset\mathbb{R}g\subset E$, Duhamel's formula
\[
e^{sB}f - e^{sA}f = \int_0^s e^{(s-r)A}(B-A)e^{rB}f\,dr \in E
\]
shows that the induced semigroups of $A$ and $B$ on $X/E$ coincide identically, proving Eq.~\eqref{eq:quotient-decay}.
\end{proof}

Proposition~\ref{prop:quotient} controls the entire linear flow---including any generalized eigenmodes and transient nonmodal growth---without requiring eigenfunction completeness or a spectral-mapping theorem.

\section{Nonlinear Convergence and Physical Blowup}
\label{sec:nonlinear}

To pass from linear quotient decay to Theorem~\ref{thm:main}, we construct a smooth time-one map in $X=\dot{H}^1(\mathbb{R}^3)$, build a codimension-five stable manifold via discrete Lyapunov--Perron iteration, and fill the five symmetry directions by Brouwer degree.

\emph{Local flow and time-one map.}---On any physical time interval of length $h_0$, the endpoint Strichartz estimate of Keel and Tao~\cite[Theorem~1.2, Eq.~(7)]{KT} with output pair $(\infty,2)$ and dual input pair $(2,6/5)$ controls the differentiated cubic nonlinearity via Sobolev embedding ($\dot{H}^1(\mathbb{R}^3)\hookrightarrow L^6(\mathbb{R}^3)$) on two factors and $L^2$ on the differentiated factor:
\begin{equation}
\|\nabla(f_1\bar{f}_2 f_3)\|_{L_t^2 L_x^{6/5}} \le C\sqrt{h_0}\prod_{j=1}^3 \|f_j\|_{L_t^\infty X}.
\label{eq:strichartz-cubic}
\end{equation}
For sufficiently small $h_0$ depending only on an $X$-norm bound, the Duhamel map is a contraction in $C_t X$, and because the nonlinearity is trilinear, the implicit function theorem yields smooth real dependence on the initial data. Moreover, for $H^1$ initial data, $\||u|^2 u\|_{L^2}\le C\|u\|_X^3$ directly ensures continuous $L^2$ persistence on every compact existence interval (Supplement, Sec.~S7).

Covering the finite similarity interval $0\le s\le 1$ (with $a=1$) by finitely many short physical intervals along the exact profile $Q$, where the rescalings remain uniformly bounded, shows that the renormalized flow $W(s;Q+f)$ exists on $[0,1]$ for small $f\in X$, is Lipschitz there, and defines a smooth time-one map
\begin{equation}
\mathcal{F}(f) = W(1;Q+f) - Q = L_1 f + N(f), \qquad L_1 = e^A,
\label{eq:time-one}
\end{equation}
with $N(0)=DN(0)=0$ and $\Lip_{B_{r_0}}(N)=O(r_0)$.

\emph{Invariant splitting and stable graph.}---In any bounded splitting $X=E\oplus X_0$, the operator $L_1$ has block upper-triangular matrix $\bigl(\begin{smallmatrix} D & C_1 \\ 0 & S \end{smallmatrix}\bigr)$, where $\sup_{j\ge 0}\|D^{-j}\|<\infty$ by Eq.~\eqref{eq:E-modes} and $\|S^j\|\lesssim e^{-\delta j}$ by Proposition~\ref{prop:quotient}. The convergent series
\begin{equation}
R_1 = -\sum_{j=0}^\infty D^{-j-1} C_1 S^j
\label{eq:R1-def}
\end{equation}
satisfies $R_1 S = D R_1 + C_1$, so its graph $X_s=\{(R_1 x_0, x_0): x_0\in X_0\}$ is an $L_1$-invariant complement to $E$. Let $P_s,P_E$ be the associated projections. Fix $0<\nu<\delta$ and consider sequences $(f_n)_{n\ge 0}$ in $X$ with norm $\sup_{n\ge 0} e^{\nu n}\|f_n\|_X$. For small $z\in X_s$, the discrete Lyapunov--Perron equation
\begin{equation}
\begin{aligned}
f_n &= L_1^n z + \sum_{j=0}^{n-1} L_1^{n-1-j} P_s N(f_j) \\
&\quad- \sum_{j=n}^\infty D^{n-1-j} P_E N(f_j)
\end{aligned}
\label{eq:LP}
\end{equation}
has operator sums bounded by geometric series with ratios $e^{-(\delta-\nu)}$ and $e^{-\nu}$, hence contracts on a small ball in the weighted sequence space. Its unique solution depends continuously on $z$, satisfies $f_{n+1}=\mathcal{F}(f_n)$ with $\|f_n\|_X=O(e^{-\nu n}\|z\|_X)$, and defines a continuous map $\Phi:B_{r_1}(X_s)\to E$ via $f_0=z+\Phi(z)$ with $\|\Phi(z)\|_X\lesssim \|z\|_X^2$. By local Lipschitz continuity of the flow on $[0,1]$, any initial perturbation $f_0=z+\Phi(z)$ yields $\|W(s)-Q\|_X=O(e^{-\nu s})$ for all $s\ge 0$.

\emph{Filling the five symmetry directions and returning to physical time.}---Write $u_0=Q+f$ and $\alpha=(a-1,x_*,\theta_0)\in\mathbb{R}^5$, and define the rescaled initial perturbation
\begin{equation}
F(\alpha,f) = a e^{-i\theta_0}(Q+f)(x_* + a\,\cdot) - Q.
\label{eq:F-sym}
\end{equation}
At $f=0$, the derivative $D_\alpha F(0,0)$ exists in $X$ (by the tail derivative bounds on $Q$) and has columns $\Lambda Q, \partial_1 Q, \partial_2 Q, \partial_3 Q, -iQ$, which define a linear isomorphism $J_0:\mathbb{R}^5\to E$ by Eq.~\eqref{eq:E-modes}. For general $f\in X$, the symmetry action is strongly continuous in $\alpha$ and has norm bounded by $a^{1/2}\|f\|_X$. Consequently,
\begin{equation}
P_E F - \Phi(P_s F) = J_0\alpha + o(|\alpha|) + O(\|f\|_X)
\label{eq:degree-eq}
\end{equation}
uniformly for small $(\alpha,f)$, using only continuity in $\alpha$ for the rough perturbation $f$ (cf.~\cite[Lemma~3.7]{KS}, here with an additional phase parameter). Fixing a sufficiently small ball $B_\rho\subset\mathbb{R}^5$ so that $o(|\alpha|)$ is smaller than $\tfrac{1}{2}|J_0\alpha|$ on $\partial B_\rho$, and then choosing $\varepsilon>0$ small enough that the $O(\|f\|_X)$ term is also dominated on $\partial B_\rho$, Brouwer degree guarantees a zero $\alpha\in B_\rho$ for every $\|f\|_X<\varepsilon$. That zero places $W(0)-Q=F(\alpha,f)$ on the stable graph of Eq.~\eqref{eq:LP}, establishing Eq.~\eqref{eq:main-rate} with $\lambda(t)/a = e^{-s}$.

Finally, $\mathcal{O}$ in Eq.~\eqref{eq:open-set} is nonempty because $C_c^\infty(\mathbb{R}^3)$ is dense in $\dot{H}^1(\mathbb{R}^3)$ (explicitly, a smooth cutoff of $Q$ at radius $R$ has squared gradient error $O(1/R)$), and $\mathcal{O}$ is open in the strong $H^1(\mathbb{R}^3)$ topology. For every $u_0\in\mathcal{O}$, the constructed solution persists in $H^1(\mathbb{R}^3)$ up to every $t<T=a^2/(2b)$, while
\begin{equation}
\|\nabla u(t)\|_2=\lambda(t)^{-1/2}\bigl(\|\nabla Q\|_2 + o(1)\bigr) \longrightarrow \infty
\label{eq:grad-blowup}
\end{equation}
as $t\uparrow T$, proving that $T$ is the exact maximal forward existence time. This completes the proof of Theorem~\ref{thm:main}.

\section{Discussion}
\label{sec:discussion}

Theorem~\ref{thm:main} recovers the open-basin conclusion of Note~2~\cite{Notes} for finite-mass data. Its Eq.~(1.5) gives, in particular, the explicit rate $(1-t/T)^{1/5}$ and Theorem~B gives continuous dependence of the collapse parameters. Here the exponent in physical time is $\nu/2>0$, since $\lambda/a=\sqrt{1-t/T}$. Our contribution is the direct full-space dissipation certificate, Theorem~\ref{thm:cert}. Note~2 uses energy estimates for $\ell\ge2$ and a spectral analysis for the remaining modes (Secs.~3--7). The present proof also treats the low modes by quadratic forms, using the same gradient norm throughout.

A related finite-rank Lyapunov correction appears in Note~7 of Ref.~\cite{Next} [Eq.~(3.1) and Proposition~3.2] for the projected radial flow one derivative higher. In $\dot H^1$, the inverse-square weight here removes infinitely many negative tail directions. A phase feedback then permits strict dissipation on the whole space, and the four negative directions are exhausted by the growing symmetry subspace. The feedback disappears upon passage to the quotient. This use of finite rank differs from splitting a nonlocal generator and estimating a forced evolution, as in the fluid stability analysis of Chen and Hou~\cite[Sec.~1.3, Eqs.~(1.20)--(1.21)]{CH}.

Two structural features of the proof are reusable beyond the cubic profile. First, the feedback-to-quotient argument (Proposition~\ref{prop:quotient}) converts strict dissipation and a matching index bound for the shifted form into exponential semigroup decay on the symmetry quotient, without spectral mapping or eigenfunction completeness. Second, the nonlinear criterion in Section~\ref{sec:nonlinear} applies to any smooth nonzero cubic profile satisfying the tail derivative bounds of Section~\ref{sec:linear} and quotient decay~\eqref{eq:quotient-decay}. The profile input is the Dahne--Figueras enclosure. The mode calculation of Ref.~\cite{Anon} uses the separate Donninger--Sch\"orkhuber enclosure.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25894552/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25894552}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}